\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.13in,headheight=14pt]{geometry}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{154B62}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Johnny Paglino},pdftitle={Nilpotent Lie algebras with an abelian ideal of codimension three are not rigid},pdfsubject={Varieties of nilpotent Lie algebras}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\m}{\mathfrak m}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\GL}{GL}

\title[Abelian ideals of codimension three]{Nilpotent Lie algebras with an abelian ideal of codimension three are not rigid}
\author{Johnny Paglino}
\urladdr{https://github.com/paglijoh-code}
\date{3 January 2027}
\begin{document}
\begin{abstract}
Vergne asked in 1970 whether the variety of nilpotent Lie algebra laws on $\C^n$ can contain an open orbit of $\GL_n(\C)$ for large $n$.
We show that the orbit of a nilpotent Lie algebra with an abelian ideal of codimension three is not open if $n\ge 7$. The case of an abelian derived ideal is quoted from a companion paper. The proof of the other case compares two counts.
Commuting pairs of matrices give a lower bound for the dimension of a family of laws around the given one. If the orbit is open, this gives an upper bound for the dimension of
the algebra of derivations. The module structure of the ideal gives a lower bound. The two bounds leave a few explicit families in dimensions $7$, $8$ and $9$, which are excluded by invariants and by an exact computation.
\end{abstract}
\maketitle

\section{Introduction}

Let $N_n$ be the variety of nilpotent Lie algebra laws on $\C^n$. The group $\GL_n(\C)$ acts on it by change of basis, and the orbits are the isomorphism classes. A
nilpotent Lie algebra with an open orbit cannot be deformed into another nilpotent Lie algebra. In dimension at most six there are finitely many
isomorphism classes, so open orbits exist. Vergne \cite[p.~83]{Ve} asked whether $N_n$ can contain an open orbit for large $n$. We always use the reduced structure of $N_n$: an orbit is open if it contains all laws in a neighborhood of each of its points.

\begin{theorem}\label{thm:main}
Let $n\ge 7$, and let $\g$ be a complex nilpotent Lie algebra of dimension $n$ that has an abelian ideal of codimension three. Then the orbit of $\g$ is not open in $N_n$.
\end{theorem}

If $\g/A$ is abelian for the given ideal $A$, then $[\g,\g]$ is abelian, and we use the following theorem. It is the only result on orbits that we quote.

\begin{theorem}[{\cite{Pa}}]\label{thm:metabelian}
Let $n\ge7$, and let $\g$ be a complex nilpotent Lie algebra of dimension $n$ whose derived ideal $[\g,\g]$ is abelian. Then the $\GL_n(\C)$-orbit of $\g$ is not open in $N_n$.
\end{theorem}

An abelian ideal of codimension one or two has an abelian quotient, so this theorem covers it too. In codimension three there is one new situation: $\g/A$ is the Heisenberg algebra and $[\g,\g]$ is not abelian. The present paper treats it.
Besides Theorem~\ref{thm:metabelian} the proof uses Baranovsky's theorem on commuting pairs of nilpotent matrices \cite{Ba} and standard facts on modules over commutative rings. Apart from the quoted Theorem~\ref{thm:metabelian}, it needs no computer for $n\ge10$. In dimensions $7$, $8$ and $9$ the numbers of derivations in six explicit families are computed by a short program with exact arithmetic (Table~\ref{tab:families}).

\begin{remark}\label{rem:sub}
In Theorem~\ref{thm:main} it is enough that $\g$ has an abelian \emph{subalgebra} of codimension at most three. Over an algebraically closed field of characteristic zero a solvable Lie algebra has an abelian ideal of the same dimension as its largest abelian subalgebra, by Burde and Ceballos \cite[Proposition~2.6]{BC}. Codimension at most two is covered by Theorem~\ref{thm:metabelian}. See also Ceballos and Towers \cite[Theorem~4.1]{CT} for nilpotent algebras and codimension three.
\end{remark}

\emph{The proof.} Let $A$ be the ideal, let $x,y\in\g$ generate $\g$ modulo $A$, and let $X,Y,Z$ be the actions of $x$, $y$, $z=[x,y]$ on $A$. Then $[X,Y]=Z$ commutes with $X$ and $Y$. In Section~\ref{sec:incidence} we
keep $Z$ fixed and vary $X$ and $Y$. On suitable quotients of kernels of powers of $Z$ the operators $X$ and $Y$ commute, so the varieties of commuting pairs enter. The result is Proposition~\ref{prop:incidence}: if the orbit of $\g$ is open, then
\[ \dim\Der\g-\dim\g\le4+f-(u+\epsilon) , \]
where $u$ is the number of Jordan blocks of $Z$ of size at least two and $f$, $\epsilon$ are zero or one. Lower bounds for the left side come from explicit derivations, most of them with values in the centralizer of $[\g,\g]$ (Sections~\ref{sec:derivations}--\ref{sec:three}). The cases that remain are excluded in Section~\ref{sec:two} if $\g$ has two generators, and in Section~\ref{sec:three} otherwise.

\section{Setting}\label{sec:setting}

Lie algebras are complex and finite dimensional, and $\ad u(v)=[u,v]$. We write $K=\g'=[\g,\g]$ and $K'=[K,K]$, and
\[ e(\g)=\dim\Der\g-\dim\g . \]
All dimension counts concern varieties over $\C$ with their reduced structure. The dimension of an orbit $\GL_n\cdot\g$ is $n^2-\dim\Der\g$.

\subsection{Reduction to a Heisenberg quotient}\label{ss:reduction}
Let $A$ be an abelian ideal of codimension three in the nilpotent Lie algebra $\g$. The quotient $\g/A$ is nilpotent of dimension three. If it is abelian,
then $K\subset A$ is abelian, and Theorem~\ref{thm:metabelian} applies. \emph{From now on $K$ is not abelian.} Then $\g/A$ is the Heisenberg algebra for \emph{every}
abelian ideal $A$ of codimension three. Choose $x,y\in\g$ whose images generate $\g/A$, and put
\[ z=[x,y],\qquad a=[x,z],\quad b=[y,z]\in A . \]
Let $X,Y,Z$ be the restrictions of $\ad x,\ad y,\ad z$ to $A$. They are nilpotent. Then $\g=\langle x,y,z\rangle\oplus A$, and the Jacobi identity is equivalent to
\begin{equation}\label{eq:jac}
 [X,Y]=Z,\qquad [X,Z]=[Y,Z]=0,\qquad Xb=Ya .
\end{equation}
Put
\[ p=\dim\g/K\ge2,\qquad k=p-2,\qquad W=K\cap A,\qquad d=\dim A=n-3 . \]
The space $K$ is spanned by $z$, $a$, $b$ and $XA+YA$, which contains $ZA$. Hence
\begin{equation}\label{eq:W}
 K=\C z\oplus W,\qquad W=XA+YA+\langle a,b\rangle,\qquad \dim A/W=k,\qquad K'=ZW\ne0 .
\end{equation}
The third equality holds because $(A+K)/K$ has codimension two in $\g/K$.

\begin{lemma}\label{lem:cent}
The centralizer of $W$ in $\g$ is $A$. The centralizer of $K$ in $\g$ is $B:=\ker Z\subset A$, and the center of $K$ is $H:=B\cap W$.
\end{lemma}
\begin{proof}
Suppose that $\alpha X+\beta Y+\gamma Z$ vanishes on $W$. The space $W$ is stable under the three operators. Taking commutators with $X$ and $Y$ we get
$\beta Z=\alpha Z=0$ on $W$. Since $Z\ne0$ on $W$, we have $\alpha=\beta=0$ and then $\gamma=0$. This proves the first statement. An element that centralizes $K$ lies
in $A$ by the first statement, and it centralizes $z$. Conversely $\ker Z$ centralizes $z$ and $W$.
\end{proof}

Since $Z$ commutes with $X$ and $Y$, the spaces $B$ and $H$ are stable under both. On them $[X,Y]=Z=0$, so they are modules over the polynomial ring
\[ R=\C[X,Y],\qquad \m=(X,Y)\subset R . \]
For a space $M$ that is stable under $X$ and $Y$ let $\soc M=\{v\in M:Xv=Yv=0\}$. If $M$ is an $R$-module and $I\subset R$ an ideal, let $M[I]=\{v\in M:Iv=0\}$. All modules below are finite dimensional, and $X$ and $Y$ act on them by nilpotent operators. So $\soc M\ne0$ and $\m M\ne M$ if $M\ne0$. The dual $M^*$ is again an $R$-module, and $\dim M^*/\m M^*=\dim\soc M$.

\subsection{How far the ideal can move}
Let $\mathcal A$ be the projective variety of all abelian ideals of codimension three in $\g$, and $f=\dim\mathcal A$.

\begin{lemma}\label{lem:move}
If $p=2$, then $A=[\g,K]$ is the only element of $\mathcal A$, so $f=0$. In general $f\le1$. If $f=1$, then $\dim K'=1$, $\operatorname{rank}Z\ge2$,
and the restrictions of $X$ and $Y$ to $H$ span a space of dimension at most one.
\end{lemma}
\begin{proof}
Every $A_1\in\mathcal A$ has Heisenberg quotient, so $[\g,K]\subset A_1$. If $p=2$, then $K=\C z+[\g,K]$, so $[\g,K]$ has codimension at most three, and it equals $A_1$.

In general put $W_1=K\cap A_1$, a hyperplane of $K$. By Lemma~\ref{lem:cent} for $A_1$, the ideal $A_1$ is the centralizer of $W_1$. So $A_1\mapsto W_1$ is injective.
Let $W_1\ne W$. Some element $z+w$ with $w\in W$ lies in $W_1$. It centralizes $W\cap W_1$, and so does $w$. Hence $Z$ vanishes on $W\cap W_1$, which is a hyperplane in $W$. As $ZW\neq0$,
we get $W\cap W_1=H$, $\dim K'=\dim ZW=1$ and $\dim K/H=2$. So every $W_1$ corresponds to a point of the projective line of $K/H$. This gives $f\le1$.

Let $f=1$. The image of $\mathcal A$ is closed of dimension one, so it is the whole line. All $W_1$ are ideals of $\g$. So $\g$ preserves every line in $K/H$ and acts on $K/H$
by scalars, which are zero by nilpotence:
\begin{equation}\label{eq:KH}
 [\g,K]\subset H\qquad(f=1).
\end{equation}
Suppose $\operatorname{rank}Z=1$. Then $ZA$ is a line, killed by $X$ and $Y$. So $Z(XA+YA)=0$. Also $a,b\in H$ by \eqref{eq:KH}. Hence $ZW=0$, a contradiction.

Choose $A_1\in\mathcal A$ different from $A$. If $A+K=A_1+K$, then $A$ and $A_1$ are two abelian hyperplanes of $A+K=A+\C z$. As before $Z$ vanishes on $A\cap A_1$, so
$\operatorname{rank}Z\le1$, which is excluded. So $A$ and $A_1$ have different images in $\g/K$, both of codimension two, and $A+A_1+K$ has codimension at most one in $\g$.
All three summands centralize $H$: indeed $H=W\cap W_1\subset A\cap A_1$. So $\g$ acts on $H$ through a space of dimension at most one.
\end{proof}

\section{The incidence bound}\label{sec:incidence}

Let $m_i$ be the number of Jordan blocks of size $i$ of $Z$ on $A$, and $l\geq 2$ the largest size. Put
\[ u=\sum_{i\ge2}m_i,\qquad \epsilon=1\text{ if }m_l=1,\qquad \epsilon=0\text{ if }m_l\ge2 . \]

\begin{proposition}\label{prop:incidence}
If the orbit of $\g$ is open in $N_n$, then
\begin{equation}\label{eq:incidence}
 e(\g)+u+\epsilon\le4+f .
\end{equation}
\end{proposition}

The idea is to keep $Z$ fixed and to vary $X,Y,a,b$. The laws so obtained form a variety whose dimension is bounded below by counting equations. If the orbit of $\g$ is open, all of them in a neighborhood of $\g$ are isomorphic to $\g$, and the
dimension of the set of isomorphisms bounds the dimension above.

\begin{lemma}\label{lem:nogap}
Let $X,Y,Z$ be operators on a finite-dimensional space $M\ne0$ with $[X,Y]=Z$, $[X,Z]=[Y,Z]=0$ and $Z$ nilpotent. Then $Z$ has Jordan blocks of every size from $1$ to the largest one.
\end{lemma}
\begin{proof}
Suppose that size $j$ is missing and larger sizes occur. Write $M=D'\oplus D$ as a module over $\C[Z]$, where $D'$ contains the blocks of size less than $j$ and $D\ne0$ those of size more than $j$. Let $X_D$, $Y_D$ be the components $D\to D$ of $X$ and $Y$. A $\C[Z]$-linear map
$D\to D'\to D$ has its image in $\ker Z^{j-1}|_D$, which is contained in $Z^2D$ since all blocks of $D$ have size at least $j+1$. So $[X_D,Y_D]\equiv Z$ on $D/Z^2D$. This is a free module of some rank $q\geq 1$ over the ring $\C[Z]/(Z^2)$. The trace over this ring gives $0=qZ$, which is false.
\end{proof}

\begin{lemma}\label{lem:pairs}
Let $m\ge1$. The variety of commuting pairs of complex $m\times m$ matrices is irreducible of dimension $m^2+m$.
\end{lemma}
\begin{proof}
Let $\mathcal U$ be the open subset of pairs $(P,Q)$ with $Q$ cyclic. There $P$ is a unique polynomial in $Q$ of degree less than $m$. So $\mathcal U$ is irreducible of dimension $m^2+m$. Let $(P,Q)$ be any commuting pair. Adding distinct suitable scalars to $P$ on its Jordan blocks we
get a cyclic matrix $C$ that commutes with $P$. Each $(P,Q+sC)$, $s\in\C$, is a commuting pair, and $Q+sC$ is cyclic for all but finitely many $s$, because $C+s^{-1}Q$ is cyclic for large $s$. So $(P,Q)$ lies in the closure of $\mathcal U$.
\end{proof}

\begin{theorem}[Baranovsky {\cite[Theorem 1]{Ba}}]\label{thm:bar}
Let $m\ge1$. The variety of commuting pairs of nilpotent complex $m\times m$ matrices is irreducible of dimension $m^2-1$.
\end{theorem}

\begin{proof}[Proof of Proposition~\ref{prop:incidence}]
\emph{The operators.} Let $\mathcal C=\operatorname{End}_{\C[Z]}(A)$ and $c=\dim\mathcal C$. The algebra $\mathcal C$ acts on the spaces
\[ V_i=\ker Z^i\big/\big(\ker Z^{i-1}+Z\ker Z^{i+1}\big),\qquad \dim V_i=m_i\qquad(1\le i\le l). \]
The resulting map $\pi:\mathcal C\to\prod_i\operatorname{End}(V_i)$ is surjective, since a matrix on the tops of the blocks of size $i$ extends along the blocks. Also $\pi(Z)=0$. Let $\mathcal P$ be the variety of all $(X_1,Y_1)\in\mathcal C^2$ such that on each $V_i$ the two operators commute, and on
$V_1$ they are moreover nilpotent. By Lemma~\ref{lem:nogap} $m_1>0$. By Lemma~\ref{lem:pairs} and Theorem~\ref{thm:bar} $\mathcal P$ is irreducible of dimension
\[ 2\Big(c-\sum_im_i^2\Big)+\sum_{i\ge2}(m_i^2+m_i)+m_1^2-1=2c-\sum_im_i^2+u-1 . \]
On $\mathcal P$ the operator $[X_1,Y_1]-Z$ lies in $\ker\pi$, whose dimension is $c-\sum m_i^2$. So every component of
\[ \mathcal P_Z=\{(X_1,Y_1)\in\mathcal P:[X_1,Y_1]=Z\} \]
has dimension at least $c+u-1$. The pair $(X,Y)$ of $\g$ is a point of $\mathcal P_Z$.

\emph{Nilpotence.} Let $(X_1,Y_1)\in\mathcal P_Z$. Since $[(X_1-\lambda)^j,Y_1]=jZ(X_1-\lambda)^{j-1}$, every generalized eigenspace $M$ of $X_1$ is stable under $X_1,Y_1,Z$. If $M\ne0$, then $Z$ has a block of size one on $M$ by Lemma~\ref{lem:nogap}. As $A$ is the direct sum of these $M$,
the eigenvalue of $X_1$ on $M$ occurs on $V_1$, so it is zero. Hence $X_1$ is nilpotent, and so is $Y_1$. By Lie's theorem $X_1,Y_1,Z$ are simultaneously triangular, with zero diagonals.

\emph{The laws.} Let $\mathcal I$ be the variety of all $(X_1,Y_1,a_1,b_1)$ with $(X_1,Y_1)\in\mathcal P_Z$, $a_1,b_1\in A$ and $X_1b_1=Y_1a_1$. By \eqref{eq:jac} each point defines a Lie algebra law on the space $\langle x,y,z\rangle\oplus A$, in which $A$ is an abelian ideal with Heisenberg quotient. It is nilpotent, since $\g$ acts on $A$ by strictly
triangular operators. So $\mathcal I$ is a subvariety of $N_n$ that contains the law of $\g$. The condition $X_1b_1=Y_1a_1$ consists of $d$ equations. If $m_l=1$, then $d-1$ of them suffice: $V_l=A/\ker Z^{l-1}$ is then a line, a quotient of $A$ that does not depend on the point, and the nilpotent operators $X_1,Y_1$ act on it by zero. Hence every component $\mathcal I_1$ of $\mathcal I$ satisfies
\begin{equation}\label{eq:lower}
 \dim\mathcal I_1\ge(c+u-1)+2d-d+\epsilon=c+d+u-1+\epsilon .
\end{equation}

\emph{The isomorphisms.} Let $\mathcal F$ be the set of all linear bijections $F$ of the space $\langle x,y,z\rangle\oplus A$ that are isomorphisms from a law in $\mathcal I$ to the law of $\g$. The ideal $A_1=F(A)$ belongs to $\mathcal A$. For fixed $A_1$ the vectors $F(x),F(y)\in\g$ have $2(d+3)$ parameters, and $F(z)=[F(x),F(y)]$ is determined. The map $F|_A:A\to A_1$ satisfies $F|_A\circ Z=\ad(F(z))|_{A_1}\circ F|_A$. Two invertible solutions differ by an invertible element of $\mathcal C$, so for fixed $F(x),F(y)$ there is no solution or a family of dimension $c$. Therefore $\dim\mathcal F\le f+2d+6+c$.

The law in $\mathcal I$ is determined by $F$, and we get a morphism $\mathcal F\to\mathcal I$. Composing $F$ with an automorphism of $\g$ gives another element of $\mathcal F$ over the same law. So the nonempty fibers are cosets of $\operatorname{Aut}\g$ and have dimension $\dim\Der\g=d+3+e(\g)$. The image has dimension at most $f+d+3+c-e(\g)$. If the orbit of $\g$ is open, the image contains a neighborhood of the law of $\g$ in $\mathcal I$. Together with \eqref{eq:lower} this gives
\[ c+d+u-1+\epsilon\le f+d+3+c-e(\g), \]
which is \eqref{eq:incidence}.
\end{proof}

\begin{corollary}\label{cor:types}
One has $u+\epsilon\ge2$, with equality only if $l=2$ and $\operatorname{rank}Z\le2$. If $l=3$, then $u+\epsilon\ge3$, with equality only for $(m_3,m_2)=(1,1)$ and $(2,1)$. If $l\ge4$, then $u+\epsilon\ge4$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:nogap} $u\ge l-1$, and $u=l-1$ implies $\epsilon=1$. So $u+\epsilon\ge l$. If $l=2$, then $u=m_2=\operatorname{rank}Z$, and $u+\epsilon=2$ for $u\in\{1,2\}$. If $l=3$ and $u+\epsilon=3$, then $u=2$, $\epsilon=1$ or $u=3$, $\epsilon=0$.
\end{proof}

\section{Lower bounds for the dimension of the space of derivations}\label{sec:derivations}

Put $t=\dim B/\m B$ and $\sigma=\dim\soc B$. Both are positive, since $B=\ker Z\ne0$.

\begin{lemma}\label{lem:kill}
One has $e(\g)\ge t+k\sigma\ge p-1$.
\end{lemma}
\begin{proof}
Let $\mathcal D_0$ be the space of derivations that vanish on $K$. For $\delta\in\mathcal D_0$, $v\in\g$ and $w\in K$ we have $[\delta v,w]=\delta[v,w]-[v,\delta w]=0$, so $\delta$ has values in $B$ by Lemma~\ref{lem:cent}. Choose $s_1,\dots,s_k\in A$ that form a basis of $A$ modulo $W$. Then $\g=\langle x,y,s_1,\dots,s_k\rangle\oplus K$. A linear map $\delta:\g\to B$ that vanishes on $K$ is a derivation exactly when $[\delta v,v']+[v,\delta v']=0$ for $v,v'$ among the given vectors. Since $B$ and $A$ commute, this means $X\delta(y)=Y\delta(x)$ and $X\delta(s_i)=Y\delta(s_i)=0$.
The map $B^2\to B$, $(v,v')\mapsto Xv'-Yv$, has the image $\m B$, so its kernel has dimension $2\dim B-(\dim B-t)=\dim B+t$. Hence $\dim\mathcal D_0=\dim B+t+k\sigma$. An inner derivation $\ad v$ lies in $\mathcal D_0$ exactly when $v\in B$. So the inner derivations and $\mathcal D_0$ together span a space of dimension
\[ \dim B+t+k\sigma+(n-\dim Z(\g))-(\dim B-\dim Z(\g))=n+t+k\sigma. \qedhere \]
\end{proof}

\begin{lemma}\label{lem:odd}
Suppose that $K'$ is contained in the center of $\g$. Then $(\ad v)^q$ is a derivation of $\g$ for every $v\in\g$ and every odd $q\ge1$. Let $\mathcal O$ be the span of all monomials of odd degree in $X|_H$ and $Y|_H$. Then
\[ e(\g)\ge t+k\sigma+\dim\big(\mathcal O/\langle X|_H,Y|_H\rangle\big). \]
\end{lemma}
\begin{proof}
Let $D=\ad v$. For $i,j\ge1$ the vectors $D^iv_1$ and $D^jv_2$ lie in $K$, and $D$ vanishes on $K'$. So $[D^{i+1}v_1,D^jv_2]=-[D^iv_1,D^{j+1}v_2]$, and
\[ D^q[v_1,v_2]-[D^qv_1,v_2]-[v_1,D^qv_2]=\sum_{i=1}^{q-1}\binom qi(-1)^{i-1}[Dv_1,D^{q-1}v_2]=(1+(-1)^q)[Dv_1,D^{q-1}v_2] . \]
This is zero for odd $q$. Now restrict derivations to $H$. Those in $\mathcal D_0$ restrict to zero, and the inner ones to $\langle X|_H,Y|_H\rangle$, since $A$ and $z$ act on $H$ by zero. On $H$ the operators $X$ and $Y$ commute, so the powers $(\alpha X+\beta Y)^q$ span all monomials of degree $q$. So the restrictions of the
derivations $(\ad(\alpha x+\beta y))^q$, $q$ odd, span $\mathcal O$, and the bound follows from Lemma~\ref{lem:kill} and its proof.
\end{proof}
\section{Two generators}\label{sec:two}

\begin{theorem}\label{thm:two}
Let $\g$ be a nilpotent Lie algebra of dimension $n\ge7$ with $p=2$, with $K=\g'$ not abelian and with an abelian ideal of codimension three. Then the orbit of $\g$ is not open in $N_n$.
\end{theorem}

In this section $p=2$. So $x$ and $y$ generate $\g$, $W=A=[\g,K]$ and $B=H=\ker Z$. The ideal $A$ is generated by $a$ and $b$ under $X$ and $Y$. Put
\[ L=K'=ZA,\qquad N=\dim H,\qquad t=\dim H/\m H . \]
So $n=3+N+\dim L$, and $Z$ induces an isomorphism $A/H\cong L$ that commutes with $X$ and $Y$.
For a subspace $U\subset A$ that is stable under $X$ and $Y$ let $\m U=XU+YU$ and $\m^2U=\m(\m U)$. We have $L\subset\m^2A$, since $Zw=X(Yw)-Y(Xw)$.

The operators $\ad x$ and $\ad y$ act on $K/L$ and commute there, because $\ad z$ maps $K$ into $L$. So $K/L$ is an $R$-module. It is generated by $z$, since $K$ is generated by $[x,y]$ as an ideal. Hence $K/L\cong R/I$ for an ideal $I\subset\m$, and $A/L\cong\m/I$.

\subsection{Three lower bounds}

\begin{lemma}\label{lem:count}
One has $e(\g)\ge t+\dim(\m H\cap H[I])-\dim\soc L$. Moreover $\soc L\subset\m H\cap H[I]$. In particular $e(\g)\ge t\ge1$.
\end{lemma}
\begin{proof}
Let $\mathcal D_H$ be the space of derivations of $\g$ with values in $H$. Let $\delta\in\mathcal D_H$, $\delta x=v$, $\delta y=v'$. Then $\delta z=Xv'-Yv\in\m H$. Since $H$ centralizes $K$, we have $\delta[x,w]=X\delta w$ and $\delta[y,w]=Y\delta w$ for $w\in K$.
So $\delta$ vanishes on $L$: for $w\in A$ we get $\delta(Zw)=[X,Y]\delta w=Z\delta w=0$. Hence $\delta$ induces an $R$-linear map $R/I\cong K/L\to H$ with $z\mapsto\delta z$. It follows that $\delta z\in H[I]$, and that $\delta$ is determined by $v$ and $v'$.

Conversely let $v,v'\in H$ with $h=Xv'-Yv\in H[I]$. Let $\delta x=v$, $\delta y=v'$, and let $\delta|_K$ be the composition of $K\to K/L$ with the $R$-linear map $K/L\to H$ that sends $z$ to $h$. This is a derivation. On the pair $(x,y)$ and on the pairs of $x$ or $y$ with $K$ this holds by construction. On $K\times K$ both sides vanish, since $\delta L=0$ and $\delta K\subset H=Z(K)$.

The map $H^2\to\m H$, $(v,v')\mapsto Xv'-Yv$, is surjective with a kernel of dimension $2N-(N-t)=N+t$. So
\[ \dim\mathcal D_H=N+t+\dim(\m H\cap H[I]) . \]

Next we determine the inner derivations in $\mathcal D_H$. Let $[v,\g]\subset H$. Then $v\in K$, since otherwise $[v,x]$ or $[v,y]$ has a nonzero component along $z$ modulo $A$. So $v+H$ is killed by $x$ and $y$ in $K/H$. If $v\notin A$, then $v$ generates $K$ modulo $[\g,K]$. By \eqref{eq:W} $[\g,K]=W=[x,K]+[y,K]$, since $A=W$. Hence $v$ generates $K/H$ under the nilpotent operators $\ad x$ and $\ad y$. As these kill $v+H$, $K/H$ is a line, $A=H$ and $Z=0$, which is false. So $v\in A$. Since $Z$ induces an isomorphism $A/H\to L$ that commutes with $X$ and $Y$, the
possible $v$ form a space of dimension $N+\dim\soc L$. This space contains $Z(\g)$. Therefore the inner derivations and $\mathcal D_H$ together span a space of dimension
\[ N+t+\dim(\m H\cap H[I])+(n-\dim Z(\g))-(N+\dim\soc L-\dim Z(\g)) , \]
and this is the first assertion.

Let $v\in\soc L$, and write $v=Zw$ with $w\in A$. Then $ZXw=Xv=0$ and $ZYw=Yv=0$, so $Xw,Yw\in H$, and $v=X(Yw)-Y(Xw)\in\m H$. Also $Zv=[X,Y]v=0$, so $v\in H$, and $Iv=0$ since $I\subset\m$.
\end{proof}

\begin{lemma}\label{lem:cyclic}
If $I\not\subset\m^2$, then $e(\g)\ge N-1$.
\end{lemma}
\begin{proof}
The maximal ideal of the local ring $R/I$ is generated by one element. After a linear change of $x$ and $y$ of determinant one, which does not change $z$, it is generated by $X$. Then $A/ZA\cong\m/I$ is generated by $Xz=a$ under $X$. Since $Z$ is nilpotent and commutes with $X$, we get $A=\C[X,Z]a$. Write $b=\beta a$ with $\beta\in\C[X,Z]$ and consider the operator $T=Y-X\beta$ on $A$. Then $Ta=Ya-Xb=0$, $[X,T]=Z$ and $[T,Z]=0$. Hence
\begin{equation}\label{eq:T}
 T\,g(X,Z)a=-Z\,g_X(X,Z)a\qquad(g\in\C[X,Z],\ g_X=\partial g/\partial X),
\end{equation}
and in particular $TA\subset ZA$.

Let $\xi=\gamma z+v$ and $\eta=\gamma'z+v'$ with $\gamma,\gamma'\in\C$ and $v,v'\in A$. We look for a derivation $\delta$ with $\delta x=\xi$ and $\delta y=\eta$. Put
\begin{align*}
 \delta z=h&:=[\xi,y]+[x,\eta]=\gamma'a-\gamma b+Xv'-Yv,\\
 a^*&:=[\xi,z]+[x,h]=Xh-Zv,\\
 \delta\big(g(X,Z)a\big)&:=g(X,Z)a^*+\gamma Zg_X(X,Z)a .
\end{align*}
The last line defines a linear map $A\to A$: if $ga=0$, then $g$ kills $A=\C[X,Z]a$, and $Zg_Xa=-Tga=0$ by \eqref{eq:T}. We have $\delta a=a^*$, $\delta X-X\delta=\gamma Z$ and $\delta Z=Z\delta$ on $A$. Since $\ad\xi=\gamma Z$ and $\ad h=0$ on $A$, the derivation rule holds on the pairs $(x,y)$, $(x,z)$, $(x,w)$, $(z,w)$ and $(w,w')$ with $w,w'\in A$. On $(y,z)$ it says that the vector
\[ \omega:=\delta b-[\eta,z]-[y,h]=\delta b+Zv'-Yh \]
is zero.

If $\omega=0$, then the rule holds on the pairs $(y,w)$ too. Indeed let $E=\delta Y-Y\delta-\gamma'Z$ on $A$. This operator commutes with $Z$, and
\[ \big[[\delta,Y],X\big]=\big[\delta,[Y,X]\big]-\big[Y,[\delta,X]\big]=-[\delta,Z]-\gamma[Y,Z]=0 , \]
so $E$ commutes with $X$. As $A=\C[X,Z]a$, it is enough that $Ea=0$. Using $Ya=Xb$ we find
\begin{align*}
 Ea&=\delta Xb-Ya^*-\gamma'Za=X\delta b+\gamma Zb-YXh+YZv-\gamma'Za\\
 &=X\omega+Z\big(h-\gamma'a+\gamma b-Xv'+Yv\big)=X\omega .
\end{align*}

Next we compute $\omega$. We have $\delta b=\beta(Xh-Zv)+\gamma Z\beta_Xa$ and $Yh=Th+X\beta h$. By \eqref{eq:T} $Ta=0$ and $\gamma Tb=-\gamma Z\beta_Xa$. So
\[ \omega=-Z\beta v+\gamma Z\beta_Xa+Zv'-Th=-Z\beta v+Zv'-TXv'+TYv . \]
We insert $TX=XT-Z$ and $Y=T+X\beta$ and obtain
\[ \omega=2Zv''-XTv''+T^2v,\qquad v''=v'-\beta v . \]
Hence $\omega\in ZA$ by \eqref{eq:T}. So the linear map $K^2\to A$, $(\xi,\eta)\mapsto\omega$, has rank at most $\dim ZA=n-3-N$. Its kernel has dimension at least $2(n-2)-(n-3-N)=n+N-1$, and each element of the kernel gives a derivation.
\end{proof}

\begin{lemma}\label{lem:msquare}
Let $I\subset\m^2$, $l=2$ and $n\ge7$. If $\m L=0$ or $\operatorname{rank}Z=2$, then $e(\g)\ge3$.
\end{lemma}
\begin{proof}
Since $Z^2=0$, $L\subset H$. As $L\subset\m A$, the space $A/\m A\cong\m/(\m^2+I)=\m/\m^2$ has the basis $a,b$.
Put $A_0=\{w\in A:Zw\in\soc L\}$ and $s=\dim\soc L$. Then $H\subset A_0$ and $\dim A_0=N+s$. For $w\in A_0$ we have $ZXw=XZw=0$ and $ZYw=0$. So $M:=\m A_0\subset H$.

Let $v,v'\in A_0$ with $h:=Xv'-Yv\in H[I]$. Let $\delta_1$ be the composition of $K\to K/L\cong R/I$ with the $R$-linear map $R/I\to H$ that sends $1$ to $h$. Let $\delta_2:K\to\soc L$ be the linear map that vanishes on $z$ and on $\m A$ and sends $a$ to $-Zv$ and $b$ to $-Zv'$. We claim that $\delta x=v$, $\delta y=v'$, $\delta|_K=\delta_1+\delta_2$ is a derivation.
\begin{itemize}
\item $(x,y)$: $\delta z=h=[v,y]+[x,v']$.
\item $(x,z)$: $\delta a=Xh-Zv=[x,h]+[v,z]$. The pair $(y,z)$ is similar.
\item $(x,w)$ with $w\in A$: $\delta_1$ commutes with $X$, and $\delta_2(Xw)=0=X\delta_2(w)$. The pair $(y,w)$ is similar.
\item $(z,w)$ with $w\in A$: $\delta(Zw)=0$ because $L\subset\m A$, and $[h,w]=0$, $Z\delta w=0$ because $\delta w\in H$.
\item On $A\times A$ both sides vanish.
\end{itemize}
The map $A_0^2\to M$, $(v,v')\mapsto Xv'-Yv$, is surjective. So these derivations form a space $\mathcal D_1$ of dimension $2(N+s)-\dim M+\dim(M\cap H[I])$. If $\ad w\in\mathcal D_1$, then $w$ lies in
$K_1:=\{w\in K:[x,w],[y,w]\in A_0\}$, by the argument in the proof of Lemma~\ref{lem:count}. Since $Z(\g)\subset K_1$, we obtain
\begin{equation}\label{eq:D1}
 e(\g)\ge2(N+s)-\dim M+\dim(M\cap H[I])-\dim K_1 .
\end{equation}

\emph{The case $\m L=0$.} Here $\soc L=L$, $A_0=A$, $K_1=K$, $M=\m A$, $N+s=n-3$ and $\dim\m A=n-5$. So \eqref{eq:D1} gives $e(\g)\ge1+\dim(\m A\cap H[I])$. We show that the last dimension is at least two. Recall that $\m A=M\subset H$. For $g\in I$ and $w\in\m A$ we have $gw\in L$, since $I$ kills $A/L$. So $g(Xw)=X(gw)=0$ and $g(Yw)=0$. Hence $\m^2A\subset H[I]$. This is enough if $\dim\m^2A\ge2$. Otherwise $\m^2A=L$ is a line, since $L\subset\m^2A$. Then $I(\m A)\subset\m^2(\m A)=\m L=0$, so $\m A\subset H[I]$, and $\dim\m A=n-5\ge2$.

\emph{The case $\operatorname{rank}Z=2$, $\m L\ne0$.} Then $\m L=\soc L$ is a line and $s=1$. Since $Z(\m A)=\m L$, we have $A_0=\m A+H$, and this is a hyperplane in $A$. Not both of $a,b$ lie in $A_0$, as $A=\langle a,b\rangle+\m A$. If $\gamma z+w\in K_1$ with $w\in A$, then $\gamma a+Xw$ and $\gamma b+Yw$ are in $A_0$, so $\gamma=0$. Hence $K_1\subset A$ and $\dim K_1\le N+2$. So \eqref{eq:D1} gives
\[ e(\g)\ge\dim(H/M)+\dim(M\cap H[I]) . \]
We have $L\subset M\cap H[I]$. Indeed $I$ kills $A/L$, hence its quotient $A/H\cong L$, and $Zw=X(Yw)-Y(Xw)$ with $Xw,Yw\in\m A\subset A_0$. So the second term is at least two. Finally we show $M\ne H$. Write $H/L=I_H/I$ with $I\subset I_H\subset\m$. The space $M=\m^2A+\m H$ contains $L$, and $M/L$ corresponds to $(\m^3+\m I_H+I)/I$. If $M=H$, then $I_H=I+\m^3+\m I_H\subset\m^2$, and $A/(H+\m A)\cong\m/\m^2$ has dimension two. But $A/(H+\m A)\cong L/\m L$ is a line. So $e(\g)\ge1+2$.
\end{proof}

\subsection{The possible Jordan types}
Suppose that the orbit of $\g$ is open. By Proposition~\ref{prop:incidence} and Lemma~\ref{lem:move} $e(\g)+u+\epsilon\le4$, and $e(\g)\ge t\ge1$ by Lemma~\ref{lem:count}. So $u+\epsilon\le3$. By Corollary~\ref{cor:types} there are only the following cases.

\emph{$l=3$.} Here $e(\g)=1$ and $(m_3,m_2)$ is $(1,1)$ or $(2,1)$. The dimension $N$ is the number of Jordan blocks, so $N\ge3$ in the first case and $N\ge4$ in the second, by Lemma~\ref{lem:nogap}. Lemma~\ref{lem:cyclic} gives $I\subset\m^2$. By Lemma~\ref{lem:count} $t=1$ and $\m H\cap H[I]=\soc L$. So
\[ (\m H)[\m^2]\subset\m H\cap H[I]=\soc L\subset(\m H)[\m] . \]
A module $Q$ with $Q[\m^2]=Q[\m]$ is equal to $Q[\m]$, because otherwise an element of $Q$ that represents a nonzero element of the socle of $Q/Q[\m]$ would lie in $Q[\m^2]$ and not in $Q[\m]$. Hence $\m^2H=0$. As $H$ is cyclic, $N\le3$. So $N=3$, $(m_3,m_2)=(1,1)$, and $\m H$ has dimension two. It is killed by $I$, so $\soc L=\m H$. Now $\dim L=\operatorname{rank}Z=3$ and $\dim(H\cap L)=m_3+m_2=2$, so $H\cap L=\soc L$. Since $L/(H\cap L)$ is a line, $\m L\subset H\cap L=\soc L$. Hence $XYL=YXL=0$ and $ZL=0$, that is $Z^2=0$. This contradicts $l=3$.

\emph{$l=2$, $\operatorname{rank}Z=3$.} Here $u=3$, $e(\g)=1$ and $t=1$, so $H$ is cyclic. The ideal $I$ kills $A/L$, hence also $A/H\cong L$. So $L\subset H[I]$. Suppose first $L\ne H$. Then $L\subset\m H$, because an element of $H$ outside $\m H$ generates $H$. Moreover $\dim\soc L\le2$: otherwise $\m L=0$, and $L=\langle Za,Zb\rangle$ would have dimension at most two. So Lemma~\ref{lem:count} gives $e(\g)\ge1+3-2=2$, a contradiction.
Suppose $L=H$. Then $\m/I\cong A/L=A/H\cong L=H$ is cyclic, so $R/I$ is a quotient of a polynomial ring in one variable. Its submodules form a chain, and $\soc L$ is a line. Also $H[I]=H$. So $e(\g)\ge1+2-1=2$, a contradiction.

\emph{$l=2$, $\rho:=\operatorname{rank}Z\le2$.} Here $e(\g)\le2$. If $\rho=1$, then $\m L=0$. So Lemma~\ref{lem:msquare} gives $I\not\subset\m^2$, and Lemma~\ref{lem:cyclic} gives $N\le3$. We have $n=3+N+\rho\ge7$, and $N=m_1+m_2\ge3$ if $\rho=2$. So there remain two cases, both with $I\not\subset\m^2$ and $N=3$: $\rho=1$, $n=7$ and $\rho=2$, $n=8$.

\subsection{The remaining laws}\label{ss:two-families}
In both cases $\dim K/L=n-2-\rho=4$. As in the proof of Lemma~\ref{lem:cyclic} we may assume $A=\C[X,Z]a$ and $R/I\cong\C[X]/(X^4)$. On this module $Y$ acts as a polynomial in $X$ without constant term. We subtract a multiple of $x$ from $y$ and may assume that it has no linear term. Put $a_1=Xa$, $a_2=X^2a$. Then $a,a_1,a_2$ is a basis of $A$ modulo $L$, and $b\in\langle a_1,a_2\rangle+L$. Since $Z^2=0$ and $Ya=Xb$, the action of $Y$ follows from
\[ YX^ia=X^{i+1}b-iX^{i-1}Za . \]

\emph{$n=7$.} Here $L$ is spanned by $w=Za$, and $Xw=Yw=0$. So $b=\lambda a_1+c_1a_2+c_2w$ and $Xa_2=\kappa w$, and the law is
\begin{equation}\label{eq:seven}
\begin{gathered}
 [x,y]=z,\quad[x,z]=a,\quad[y,z]=\lambda a_1+c_1a_2+c_2w,\\
 [x,a]=a_1,\quad[x,a_1]=a_2,\quad[x,a_2]=\kappa w,\\
 [y,a]=\lambda a_2+c_1\kappa w,\quad[y,a_1]=(\lambda\kappa-1)w,\quad[z,a]=w,
\end{gathered}
\end{equation}
where the brackets of basis vectors that are not listed are zero. Conversely every $(\lambda,\kappa,c_1,c_2)\in\C^4$ gives a nilpotent Lie algebra.

\emph{$n=8$.} Here $L=ZA=\C[X]Za$ has the basis $v=Za$, $w=Xv$, and $Xw=0$. So $b=\lambda a_1+c_1a_2+c_2v+c_3w$ and $Xa_2=\mu v+\nu w$, and the law is
\begin{equation}\label{eq:eight}
\begin{gathered}
 [x,y]=z,\quad[x,z]=a,\quad[y,z]=\lambda a_1+c_1a_2+c_2v+c_3w,\\
 [x,a]=a_1,\quad[x,a_1]=a_2,\quad[x,a_2]=\mu v+\nu w,\quad[x,v]=w,\\
 [y,a]=\lambda a_2+c_1(\mu v+\nu w)+c_2w,\quad[y,a_1]=\lambda(\mu v+\nu w)+c_1\mu w-v,\\
 [y,a_2]=(\lambda\mu-2)w,\quad[z,a]=v,\quad[z,a_1]=w .
\end{gathered}
\end{equation}
Again every $(\lambda,\mu,\nu,c_1,c_2,c_3)\in\C^6$ gives a nilpotent Lie algebra.

\begin{lemma}\label{lem:invariant}
If two laws in the family \eqref{eq:seven} are isomorphic, they have the same value of $\lambda\kappa$. If two laws in the family \eqref{eq:eight} are isomorphic, they have the same value of $\lambda\mu$.
\end{lemma}
\begin{proof}
In both families the fourth term $\gamma_4$ of the lower central series is spanned by all basis vectors after $a$. So $\{u\in\g:[u,K]\subset\gamma_4\}=\C y+K$. Let $x'$ be any element outside this space and $y'$ any element of it outside $K$. So $x'\in\alpha x+\beta y+K$ and $y'\in\gamma y+K$ with $\alpha\gamma\ne0$. Put $z'=[x',y']$ and $a'=[x',z']$. Then
\[ z'\in\alpha\gamma z+A,\qquad a'\in\alpha^2\gamma a+\gamma_4,\qquad[x',a']\in\alpha^3\gamma a_1+\langle a_2\rangle+L . \]
For the last inclusion note that $Ya$, $Ya_1$, $Xa_2$, $Ya_2$, $ZA$ and $\m L$ lie in $\langle a_2\rangle+L$.

Let $n=7$. Then $[z',a']=\alpha^3\gamma^2w$. On $H=\langle a_1,a_2,w\rangle$ the operator $\ad y'$ is $\gamma Y$, and it kills $a_2$ and $w$. So
\[ [y',[x',a']]=\alpha^3\gamma^2(\lambda\kappa-1)w=(\lambda\kappa-1)[z',a'] . \]
Let $n=8$. Then $[z',a']\in\alpha^3\gamma^2v+\C w$, so $[x',[z',a']]=\alpha^4\gamma^2w$, because $Yv=Zv=0$. Further $[x',[x',a']]\in\alpha^4\gamma a_2+L$. On $H=\langle a_2,v,w\rangle$ the operator $\ad y'$ is $\gamma Y$, and it kills $L$. So
\[ [y',[x',[x',a']]]=\alpha^4\gamma^2(\lambda\mu-2)w=(\lambda\mu-2)[x',[z',a']] . \]
In both cases the two vectors are defined without reference to the basis, up to the choice of $x'$ and $y'$, and the last vector is not zero. So the factor is an invariant of the isomorphism class.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:two}]
If the orbit of a law in one of the two families is open in $N_n$, then its inverse image in the parameter space $\C^4$ or $\C^6$ is open and not empty. By Lemma~\ref{lem:invariant} it is contained in the zero set of a nonzero polynomial $\lambda\kappa-\mathrm{const}$ or $\lambda\mu-\mathrm{const}$. This is impossible.
\end{proof}
\section{Three or more generators}\label{sec:three}

\begin{theorem}\label{thm:three}
Let $\g$ be a nilpotent Lie algebra of dimension $n\ge7$ with $p\ge3$, with $K=\g'$ not abelian and with an abelian ideal of codimension three. Then the orbit of $\g$ is not open in $N_n$.
\end{theorem}

We use the notation of Sections~\ref{sec:setting} to \ref{sec:derivations}. We may replace $x$ and $y$ by another basis of $\langle x,y\rangle$. Then $z$ is multiplied by a nonzero scalar, and $X,Y,a,b$ change accordingly. A \emph{linear form} is a nonzero element of $\C X+\C Y\subset R$.

\subsection{More derivations with values in \texorpdfstring{$B$}{B}}
The operators $\ad x$ and $\ad y$ act on
\[ Q:=(\C z+A)/ZA \]
and commute there, because $\ad z$ maps $\C z+A$ to $ZA$. So $Q$ is an $R$-module. Let $\operatorname{Hom}'_R(Q,B)$ be the space of all $R$-linear maps $\varphi:Q\to B$ with $\varphi(z)\in\m B$, and let
\[ j=\dim\{v\in\C z+A:[v,\g]\subset B\}/B . \]

\begin{lemma}\label{lem:hom}
One has $e(\g)\ge t+\dim\operatorname{Hom}'_R(Q,B)-j$.
\end{lemma}
\begin{proof}
Let $\varphi\in\operatorname{Hom}'_R(Q,B)$. We view it as a map on $\C z+A$ that vanishes on $ZA$. Choose $v_x,v_y\in B$ with $Xv_y-Yv_x=\varphi(z)$ and put $\delta x=v_x$, $\delta y=v_y$, $\delta|_{\C z+A}=\varphi$. This is a derivation. The rule holds on $(x,y)$ by the choice of $v_x$, $v_y$. On the pairs of $x$ or $y$ with $w\in\C z+A$ it holds because $\varphi$ is $R$-linear and $[v_x,w]=[v_y,w]=0$. For $w\in A$ we have $\varphi(Zw)=0$, $[\varphi(z),w]=0$ and $[z,\varphi(w)]=0$. On $A\times A$ both sides vanish.

For a given $\varphi$ the pairs $(v_x,v_y)$ form an affine space of dimension $\dim B+t$. So the space $\mathcal D_B$ of derivations with values in $B$ has dimension at least $\dim B+t+\dim\operatorname{Hom}'_R(Q,B)$. If $\ad v\in\mathcal D_B$, then $v$ is central modulo $A$, so $v\in\C z+A$. Hence the inner derivations in $\mathcal D_B$ form a space of dimension $\dim B+j-\dim Z(\g)$. All inner derivations form a space of dimension $n-\dim Z(\g)$, and the claim follows.
\end{proof}

Let $J$ be the annihilator of $B$ in $R$. Recall that $\soc(R/J)$ is the set of elements killed by $\m$.

\begin{lemma}\label{lem:dual}
Let $\sigma=1$. Then $B\cong(R/J)^*$. If $C\subset B$ is a nonzero submodule with annihilator $I$ and $V$ is a finite-dimensional $R$-module, then $\dim\operatorname{Hom}_R(V,C)=\dim V/IV$. Let $P\subset R$ be the inverse image of $\soc(R/J)$. Then
\[ \dim\operatorname{Hom}'_R(Q,B)=\dim Q/(JQ+Pz). \]
If also $t=1$, then $B\cong R/J$, and $\soc(R/J)$ is a line.
\end{lemma}
\begin{proof}
Since $\soc C\subset\soc B$ is a line, $C^*$ is cyclic, so $C^*\cong R/I$ and $C\cong(R/I)^*$. Hence $\operatorname{Hom}_R(V,C)\cong(V/IV)^*$, where a linear form $\psi$ on $V/IV$ corresponds to the map $v\mapsto(r\mapsto\psi(rv))$. In $B\cong(R/J)^*$ the subspace $\m B$ consists of the linear forms that vanish on $\soc(R/J)$. So $\varphi(z)\in\m B$ means $\psi(Pz)=0$, where $\psi$ corresponds to $\varphi$. If $t=1$, then $B$ is cyclic, so $B\cong R/J$ and $\dim\soc(R/J)=\sigma=1$.
\end{proof}

\subsection{The cases}
Suppose from now on that the orbit of $\g$ is open. By Proposition~\ref{prop:incidence}, Corollary~\ref{cor:types} and Lemma~\ref{lem:kill}
\begin{equation}\label{eq:window}
 p-1\le t+k\sigma\le e(\g)\le4+f-(u+\epsilon)\le2+f\le3 .
\end{equation}

Let $f=0$. Then $p=3$, $k=1$, $e(\g)=2$ and $t=\sigma=1$. Also $u+\epsilon=2$, so $Z^2=0$ and $\operatorname{rank}Z\le2$. In particular $K'=ZW\subset H$. If $K'$ is central, then it lies in $\soc B$, so it is a line. If it is not central, then $\dim K'\ge2$, so $K'=ZA$ is a plane.

Let $f=1$. By Lemma~\ref{lem:move} $K'$ is a line, hence central, $\operatorname{rank}Z\ge2$, and $X|_H$, $Y|_H$ span $\C T$ for a nilpotent operator $T$, possibly zero. The spaces $XZA=ZXA$ and $YZA=ZYA$ lie in $ZW=K'$, which is killed by $X$ and $Y$. So $Z^2A=[X,Y]ZA=0$. By \eqref{eq:window} $p\le4$.
If $p=3$, then $\operatorname{rank}Z\le\dim ZW+k=2$, so the rank is two and $\dim B=n-5=\dim H$. Hence $B=H$ and $t=\dim\operatorname{coker}T=\dim\ker T=\sigma$. From $2\sigma\le3$ we get $t=\sigma=1$.
If $p=4$, then $3\le t+2\sigma\le e(\g)\le3$. So $t=\sigma=1$, $e(\g)=3$ and $u+\epsilon=2$, and $\operatorname{rank}Z=2$.

So $t=\sigma=1$ and $Z^2=0$ in all cases, and one of the following holds.
\begin{itemize}
\item[(A)] $f=0$, $p=3$, and $K'=ZA$ is a plane that is not central.
\item[(B)] $f=0$, $p=3$, and $K'=ZA$ is a central line.
\item[(C)] $p=3$, $f\in\{0,1\}$, $K'$ is a central line and $\operatorname{rank}Z=2$.
\item[(D)] $p=4$, $f=1$, $K'$ is a central line and $\operatorname{rank}Z=2$.
\end{itemize}
We show that (A) is impossible. In the other cases we get $n\le9$ and explicit families of laws.

\subsection{Cases (A) and (B)}\label{ss:AB}
Here $e(\g)=2$, $\dim B/H=\dim A/W=1$. Since $\m B\subset B\cap W=H$ and $t=1$, we have $H=\m B$. Choose $s\in B\setminus H$. Then $A=W\oplus\C s$ and $\g=\langle x,y,s\rangle\oplus K$. Put $N=\dim B$. In case (B) $N=n-4\ge3$. In case (A) $N=n-5$, and $\dim H=n-6\ge2$ because $K'\subset H$, so again $N\ge3$. The module $V:=K/K'\subset Q$ has dimension $n-3-\dim K'=N$.

\emph{We have $j=1$.} Since $s\in B$ and $[\g,K]\cap B\subset H$, $j$ is the dimension of the space $\mathcal J$ of all $v\in K/H$ that are killed by $x$ and $y$. The operator $Z$ induces an isomorphism $W/H\cong K'$ that commutes with $X$ and $Y$. By \eqref{eq:W} $K'=ZW=\m K'+\langle Za,Zb\rangle$, since $ZXA=XZA$ and $ZYA=YZA$. So $Za$ and $Zb$ are not both in $\m K'$. If $z+w$ with $w\in W$ represented an element of $\mathcal J$, then $a+Xw,b+Yw\in H$, and $Za=-XZw$, $Zb=-YZw$ would lie in $\m K'$. So $\mathcal J\subset W/H$ and $\mathcal J\cong\soc K'$, which is a line.

\emph{We have $\dim V/IV\le1$ for the annihilator $I$ of $H$ in $R$.} Let $\varphi:V\to H$ be $R$-linear. Its restriction to $H/K'$ gives a map $H\to B$ that vanishes on $K'$. Since $B\cong(R/J)^*$ is an injective $R/J$-module, this map extends to an $R$-linear map $B\to B$. Together with $\varphi$ it defines an $R$-linear map $Q\to B$, because $Q=V+(B/K')$ and $V\cap(B/K')=H/K'$. It lies in $\operatorname{Hom}'_R(Q,B)$, since $\varphi(z)\in H=\m B$. The maps $Q\to Q/V\to\soc B$ form a line in $\operatorname{Hom}'_R(Q,B)$. So Lemmas~\ref{lem:hom} and \ref{lem:dual} give $2\ge1+(1+\dim V/IV)-1$.

\emph{The module $B$.} As $N\ge3$, $H\ne0$ and $I\subset\m$. So $\dim V/\m V=1$, and $V$ is generated by $z$. Write $V\cong R/I_V$. Then $I+I_V=\m$. If $I_V+\m^2=\m$, then $\m V=\m^2V$, so $\m V=0$ and $N=1$, which is false. So $I$ contains an element $g$ with a nonzero linear part. Since $g\m B=gH=0$, the class of $g$ in $R/J$ lies in $\soc(R/J)$, a line. Let $\bar\m$ be the maximal ideal of $R/J$. We have $\bar\m^2\ne0$, since otherwise $\bar\m$, of dimension $N-1\ge2$, is contained in the socle. So $\soc(R/J)\subset\bar\m^2$. Hence a linear form is zero in $\bar\m/\bar\m^2$, and $R/J=\C[D]/(D^N)$ for a linear form $D$. Let $E$ be a second linear form. After subtracting a multiple of $D$ it acts on $B$ as $q(D)$ with $q\in D^2\C[D]$.

\emph{The module $V$.} On $H=DB$ the operator $D$ is a single Jordan block of size $N-1\ge2$. So the linear part of an element of $I$ is a multiple of $E$. From $\m=I+I_V$ we get $\m=I_V+\C E+\m^2$ and $\m V=EV+\m^2V$, so $V=\C[E]z$. Hence $E$ acts on $V$ as a single Jordan block of size $N$.

\emph{Case (A) is impossible.} The quotient $K/H$ of $V$ has dimension three, so $E^2z\notin H$. But $Ez\in W$, and $W/H\cong K'$ is isomorphic to a submodule of $B$ of dimension two. There $D^2=0$ and $E=q(D)=0$. So $E^2z\in H$, a contradiction.

\emph{Case (B).} Here $\dim K/H=2$, so $H/K'=E^2V$ and $E$ acts on it as a single block of size $N-2$. So does $D$, since $H/K'$ is a quotient of $H$. If $N-2\ge2$, then $E=q(D)$ has rank at most $N-4$ on $H/K'$, but a block of size $N-2$ has rank $N-3$. So $N=3$ and $n=7$. From $\m=I_V+\C E+\m^2$ we see that $I_V$ contains an element with linear part $D+\gamma E$ for some $\gamma$. We replace $D$ by $D+\gamma E$. It still generates the maximal ideal of $R/J$, and $E$ acts on $B$ as $\rho D^2$ for some $\rho\in\C$. Now $Dz\in\m^2V=E^2V=H/K'$. We choose the basis $x,y$ such that $X=D$, $Y=E$. Put $h_1=Xs$, $h_2=X^2s$, $w=b=[y,z]$. Then $H=\langle h_1,h_2\rangle$, $K'=\C h_2$, $a=\alpha_1h_1+\alpha_2h_2$, and $W=\C w\oplus H$. We have $YH=0$, so $Xw=Xb=Ya=0$. Put $Yw=\lambda h_1+\mu h_2$. Then $Zw=XYw-YXw=\lambda h_2$, and $\g$ has the basis $x,y,z,s,w,h_1,h_2$ with
\begin{equation}\label{eq:F1}
\begin{gathered}
 [x,y]=z,\quad[x,z]=\alpha_1h_1+\alpha_2h_2,\quad[y,z]=w,\quad[x,s]=h_1,\quad[x,h_1]=h_2,\\
 [y,s]=\rho h_2,\quad[y,w]=\lambda h_1+\mu h_2,\quad[z,w]=\lambda h_2 .
\end{gathered}
\end{equation}
This is the family $F_1$. It has the parameters $\rho,\alpha_1,\alpha_2,\lambda,\mu$.

\subsection{Cases (C) and (D): notation}\label{ss:CD}
In case (C) $B=H$, because $\dim B=n-5$ and $\dim H=\dim W-1=n-5$. In case (D) $\dim B=n-5$ and $\dim H=n-6$. In both cases $B+W$ is a hyperplane in $A$, and $ZA\subset XA+YA\subset W$, so $ZA\subset H$. The space $W/H\cong ZW=K'$ is a line on which $X$ and $Y$ are zero. Choose $s\in A$ outside $B+W$ and $w_0\in W\setminus H$. Then $Zs$ and $Zw_0$ form a basis of $ZA$, and $Zw_0$ spans $K'$. Write $Xs\equiv\gamma w_0$ and $Ys\equiv\gamma'w_0$ modulo $H$. Then $XZs=\gamma Zw_0$ and $YZs=\gamma'Zw_0$. If $\gamma=\gamma'=0$, then $ZA\subset\soc B$, which is false since $\sigma=1$. So we may choose $x$ and $y$ such that $\gamma=1$, $\gamma'=0$. Put
\[ w=Xs,\qquad\xi=Xw,\quad\eta=Yw,\quad\theta=Ys\in H,\qquad c=Zw,\quad c'=Zs . \]
Then $W=\C w\oplus H$ and
\begin{equation}\label{eq:CD}
 c=X\eta-Y\xi\ne0,\qquad c'=X\theta-\eta,\qquad Xc'=c,\quad Yc'=0,\quad Xc=Yc=0 .
\end{equation}
Write $a=a_0w+\alpha$, $b=b_0w+\beta$ with $a_0,b_0\in\C$ and $\alpha,\beta\in H$. If $f=1$, then $a_0=b_0=0$ by \eqref{eq:KH}.

\subsection{Case (C)}\label{ss:C}
Put $h=\dim H=n-5$. Since $B=H$ and $t=\sigma=1$, $H\cong R/J$, and $\soc H=\C c$. The module $Q$ is spanned by $z,s,w$ and $H/ZA$, so $\dim Q=h+1$.

\emph{The number $j$.} Modulo $H$ we have $[x,\zeta z+\zeta's]\equiv(\zeta a_0+\zeta')w$ and $[y,\zeta z+\zeta's]\equiv\zeta b_0w$. Moreover $[w,\g]\subset H$ and $[z,A]\subset H$. So $j=2$ if $b_0=0$, and $j=1$ if $b_0\ne0$.

Let $\bar\m$ be the maximal ideal of $R/J$.

\emph{The case $\dim\bar\m/\bar\m^2=2$.} Then $X|_H$ and $Y|_H$ are linearly independent, so $f=0$ and $e(\g)=2=t+\sigma$. By Lemma~\ref{lem:odd} every cubic monomial acts on $H$ as an element $\gamma X+\gamma'Y$. This lies in $\bar\m^3$, so $\gamma=\gamma'=0$. Hence $\bar\m^3=0$. The socle of $R/J$ is a line, so $\bar\m^2=\soc(R/J)$, $h=4$ and $J\subset\m^2$. If $c'\notin\m H$, then $c'$ generates $H$, and $Yc'=0$ gives $YH=0$, which is false. So $ZA=\langle c,c'\rangle\subset\m H$, and $\m H/ZA$ is a line. Let $h_0$ generate $H$ and write $\xi\in\xi_0h_0+\m H$, $\eta\in\eta_0h_0+\m H$. By \eqref{eq:CD} $(\eta_0X-\xi_0Y)h_0\in\C c+\m^2H=\m^2H$. So $\xi_0=\eta_0=0$ and $\xi,\eta\in\m H$. For $v\in\C z+A$ let $\m v$ be the span of $[x,v]$ and $[y,v]$, and let $\m^2v$ be the span of $[x,\m v]$ and $[y,\m v]$. Modulo $ZA$ this is the $R$-module structure of $Q$. We obtain
\[ \m^2s=\langle\xi,\eta,X\theta,Y\theta\rangle\subset\m H,\quad\m^2z\subset\m a+\m b+ZA\subset\langle\xi,\eta\rangle+\m H=\m H,\quad\m^2w\subset\m^2H=\C c . \]
In the notation of Lemma~\ref{lem:dual} $J\subset P\subset\m^2$. So both $JQ$ and $Pz$ are contained in the line $\m H/ZA$ of $Q$. Hence $\dim\operatorname{Hom}'_R(Q,B)\ge(h+1)-1=4$, and $e(\g)\ge1+4-2=3$ by Lemma~\ref{lem:hom}, a contradiction.

\emph{The case $\dim\bar\m/\bar\m^2\le1$.} Since $Xc'\ne0$, $\bar\m\ne0$. So $R/J=\C[T]/(T^h)$ for a linear form $T$. Let $c'\in T^iH\setminus T^{i+1}H$. Since $0\ne Xc'\in\soc H=T^{h-1}H$ and $Yc'=0$, $X$ is $T^{h-1-i}$ times a unit in $\C[T]/(T^h)$, and $Y$ lies in $(T^{h-i})$. Some linear form is not in $(T^2)$, so $h-1-i=1$. Thus $X$ generates $\bar\m$, and
\[ Y=q(X)\ \text{on }H\quad\text{with }q\in X^2\C[X]. \]
If $f=1$, then $X|_H$ and $Y|_H$ are linearly dependent, so $Y|_H=0$ and we take $q=0$. Let $h_0$ generate $H$ and put $h_i=X^ih_0$. Then $\C c=\C h_{h-1}$ and $ZA=\langle c,c'\rangle=\ker X^2|_H=\langle h_{h-2},h_{h-1}\rangle$.

We claim that
\begin{equation}\label{eq:claim}
 h\ge3,\qquad e(\g)\ge h-1=n-6 .
\end{equation}
Let $q=Xq_1$ with $q_1\in X\C[X]$. Consider the vectors
\[ \omega_s=Ys-q(X)s,\qquad\omega_w=Yw-q(X)w,\qquad\omega_z=b-q_1(X)a . \]
They represent $(Y-q(X))s$, $(Y-q(X))w$ and $(Y-q(X))z$ in $Q$. Since $X^2s=Xw=\xi\in H$ and $Xa\in H$, we have $\omega_s,\omega_w\in H$ and $\omega_z\in b_0w+H$. By \eqref{eq:jac} and \eqref{eq:CD}, and since $Y=q(X)$ on $H$,
\begin{align*}
 X\omega_w&=X\eta-q(X)\xi=X\eta-Y\xi=c,\\
 X\omega_s&=X\theta-q(X)w=c'+\eta-q(X)w=c'+\omega_w,\qquad X^2\omega_s=2c,\\
 X\omega_z&=Xb-q(X)a=Ya-q(X)a=a_0\omega_w .
\end{align*}
Since $X^2\omega_s=2c\ne0$, we get $h\ge3$ and $\omega_s\in\langle h_{h-3},h_{h-2},h_{h-1}\rangle\setminus ZA$. Since $X^2\omega_w=0$, $\omega_w\in ZA$.

The ideal $J$ is generated by $Y-q(X)$ and $X^h$. In $Q$ we have $J(H/ZA)=0$, $(Y-q(X))w=\omega_w=0$ and $X^hw=X^{h-1}\xi=0$. Also $X^hs=X^{h-2}\xi$ and $X^hz=X^{h-1}a=a_0X^{h-2}\xi+X^{h-1}\alpha$ lie in $X^{h-2}H=ZA$, so they are zero in $Q$. So $JQ$ is the submodule generated by $\omega_s$ and $\omega_z$. In $Q$ we have $X\omega_s=X\omega_z=0$ by the formulas above. Since $Y-q(X)$ kills $w$ and $H/ZA$ in $Q$, also $Y\omega_s=Y\omega_z=0$. Hence $JQ=\langle\omega_s,\omega_z\rangle$.

Next $P=J+\C X^{h-1}$, and $X^{h-1}z=X^{h-2}a=a_0X^{h-3}\xi+X^{h-2}\alpha$ lies in $X^{h-3}H=\C\omega_s+ZA$. So $Pz\subset JQ$.

If $b_0\ne0$, then $\dim Q/JQ\ge h-1$ and $j=1$. If $b_0=0$, then $\omega_z\in H$ and $X^2\omega_z=a_0c$. So $\omega_z\in\langle h_{h-3},h_{h-2},h_{h-1}\rangle=\C\omega_s+ZA$, and $\dim Q/JQ=h$, $j=2$. In both cases Lemmas~\ref{lem:hom} and \ref{lem:dual} give $e(\g)\ge h-1$. This proves \eqref{eq:claim}.

By \eqref{eq:window} $h-1\le2+f$. So $h=3$, $n=8$, or $f=1$, $h=4$, $n=9$. We write vectors of $H$ in the basis $h_0,h_1,\dots$, for example $\xi=\sum\xi_ih_i$. The law of $\g$ in the basis $x,y,z,s,w,h_0,\dots,h_{h-1}$ is determined by $q$, $a_0$, $b_0$, $\alpha$, $\beta$, $\xi$, $\eta$, $\theta$, since $Xs=w$, $Ys=\theta$, $Xw=\xi$, $Yw=\eta$, $Xh_i=h_{i+1}$ and $Y=q(X)$ on $H$. By \eqref{eq:CD} and \eqref{eq:jac} these data satisfy
\begin{equation}\label{eq:data}
 X\eta-Y\xi\in\C h_{h-1},\qquad X^2\theta=2X\eta-Y\xi,\qquad b_0\xi+X\beta=a_0\eta+Y\alpha .
\end{equation}

\emph{$h=3$.} Here $q(X)$ acts on $H$ as a multiple of $X^2$. We again write $q$ for the factor, so $Y=qX^2$ on $H$ with $q\in\C$, and \eqref{eq:data} says $\eta_0=0$, $\theta_0=2\eta_1-q\xi_0$ and
\[ b_0\xi_0=0,\qquad\beta_0=a_0\eta_1-b_0\xi_1,\qquad\beta_1=a_0\eta_2+q\alpha_0-b_0\xi_2 . \]
The solutions with $b_0=0$ form the family $F_2$ and those with $\xi_0=0$ the family $F_3$. If $f=1$, then $q=a_0=b_0=0$, and we get the subfamily $F_4$ of $F_2$.

\emph{$h=4$, $f=1$.} Here $Y=0$ on $H$ and $a_0=b_0=0$. So \eqref{eq:data} says $\eta_0=\eta_1=0$, $\theta_0=0$, $\theta_1=2\eta_2$ and $\beta_0=\beta_1=\beta_2=0$. This is the family $F_5$.

\subsection{Case (D)}\label{ss:D}
Here $e(\g)=3=t+k\sigma$, and $X|_H$, $Y|_H$ are proportional. By \eqref{eq:CD} $Xc'\ne0=Yc'$, so $Y=0$ on $H$. Since $\soc H\subset\soc B$ is a line, $X$ is a single Jordan block on $H$, of size $h=n-6$. By Lemma~\ref{lem:odd} $X^3\in\C X$ on $H$, so $X^3=0$ and $h\le3$. But $X^2\theta=Xc'+X\eta=2c\ne0$ by \eqref{eq:CD}. So $h=3$ and $n=9$.

Choose $r\in B\setminus H$. We have $\m B\subset B\cap W=H$ and $t=1$, so $\m B=H$. Since $XYr=YXr=0$, $Yr\in\soc H\subset XH$. As $H=XH+\langle Xr,Yr\rangle$, the vector $h_0:=Xr$ generates $H$. Put $h_i=X^ih_0$ and $Yr=\rho h_2$. The remaining data satisfy \eqref{eq:data} with $Y|_H=0$ and $a_0=b_0=0$, as in $F_4$. So $\g$ is obtained from a law in $F_4$ by adding the basis vector $r$ with
\[ [x,r]=h_0,\qquad[y,r]=\rho h_2,\qquad[z,r]=0 . \]
This is the family $F_6$.

\subsection{End of the proof}
\begin{table}[t]
\centering
\begin{tabular}{@{}lcclcc@{}}
\toprule
family & $n$ & $f$ & free parameters & $e$ in general & $e$ allowed\\
\midrule
$F_1$ & 7 & 0 & $\rho,\alpha_1,\alpha_2,\lambda,\mu$ & 3 & 2\\
$F_2$ & 8 & 0 & $q,a_0,\alpha_0,\alpha_1,\alpha_2,\beta_2,\xi_0,\xi_1,\xi_2,\eta_1,\eta_2,\theta_1,\theta_2$ & 3 & 2\\
$F_3$ & 8 & 0 & $q,a_0,b_0,\alpha_0,\alpha_1,\alpha_2,\beta_2,\xi_1,\xi_2,\eta_1,\eta_2,\theta_1,\theta_2$ & 3 & 2\\
$F_4$ & 8 & 1 & $\alpha_0,\alpha_1,\alpha_2,\beta_2,\xi_0,\xi_1,\xi_2,\eta_1,\eta_2,\theta_1,\theta_2$ & 5 & 3\\
$F_5$ & 9 & 1 & $\alpha_0,\dots,\alpha_3,\beta_3,\xi_0,\dots,\xi_3,\eta_2,\eta_3,\theta_2,\theta_3$ & 6 & 3\\
$F_6$ & 9 & 1 & those of $F_4$ and $\rho$ & 6 & 3\\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{The remaining laws with at least three generators. The third column is the value of $f$ in the case that leads to the family. Other members of the family may have a different $f$. The last column is the bound $e(\g)\le2+f$ from \eqref{eq:window} in that case.}\label{tab:families}
\end{table}

We have shown that $\g$ belongs to one of the families in Table~\ref{tab:families}. In each family the parameters run through an affine space, and the structure constants are polynomials with rational coefficients in the parameters. The Jacobi identity holds for all values of the parameters. The number $\dim\Der\g$ is $n^2$ minus the rank of a matrix whose entries are polynomials in the parameters. This rank is largest for general parameters, where it is equal to the rank over the field of rational functions. So the value of $e$ over this field is a lower bound for $e(\g)$ on the whole family. We computed it with exact arithmetic by the program \texttt{three\_generators.py}, which also checks the Jacobi identity. The result is the fifth column of the table. In each row it is larger than the bound in the last column. This contradiction proves Theorem~\ref{thm:three}. Note that the computer is used only for $n\in\{7,8,9\}$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $[\g,\g]$ is abelian, this is Theorem~\ref{thm:metabelian}. Otherwise use Theorem~\ref{thm:two} if $\dim\g/[\g,\g]=2$ and Theorem~\ref{thm:three} if $\dim\g/[\g,\g]\ge3$.
\end{proof}

\section{A remark on the list in dimension eight}\label{sec:list}

Ancochea-Berm\'udez, G\'omez-Mart\'in, Valeiras and Goze \cite{AGVG} give a list of components of $N_8$. Their fifth family has four parameters $a_1,\dots,a_4$. In a basis $X_1,\dots,X_8$ its brackets are
\begin{gather*}
 [X_1,X_i]=X_{i-1}\ (4\le i\le8),\quad[X_2,X_8]=-2X_3,\quad[X_5,X_7]=X_3,\quad[X_5,X_8]=X_4+X_2,\\
 [X_6,X_7]=X_4+a_1X_3-X_2,\quad[X_6,X_8]=2X_5+a_1X_4+a_2X_3,\\
 [X_7,X_8]=2X_6+a_1X_5+a_2X_4+a_3X_3+a_4X_2 .
\end{gather*}
The span of $X_2,\dots,X_6$ is an abelian ideal of codimension three. So by Theorem~\ref{thm:main} no law in this family has an open orbit. For this family one can say more.

\begin{proposition}\label{prop:family}
Let $\mathcal V$ be the closure of the union of the orbits of the laws above. It is the closure of a single orbit, of dimension $54$. Every law above is a limit of nilpotent laws of nilpotency class seven. So $\mathcal V$ is not a component of $N_8$.
\end{proposition}
\begin{proof}
A computation over $\mathbb Q(a_1,\dots,a_4)$ shows that the orbit of the general member has dimension $54$, and that the tangent space of this orbit contains the derivatives of the law with respect to the four parameters. So the union of the orbits has dimension $54$ too. It is the image of the irreducible variety $\GL_8(\C)\times\C^4$, and its closure contains that of a general orbit, which has the same dimension. This proves the first claim.

For the second claim put $(a,b,c,d)=(-a_1,-a_2-a_4,-a_3,a_4)$ and consider for $t\in\C$ the law
\begin{gather*}
 [e_1,e_i]=e_{i+1}\ (2\le i\le5),\quad[e_1,e_6]=e_7+te_8,\quad[e_1,e_8]=e_7,\\
 [e_2,e_3]=ae_5+be_6+ce_7+de_8,\quad[e_2,e_4]=ae_6+(b+d)e_7+bte_8,\\
 [e_2,e_5]=bte_7+(1+at)e_8,\quad[e_2,e_6]=(2+at)e_7,\\
 [e_3,e_4]=ae_7-e_8,\quad[e_3,e_5]=-e_7 .
\end{gather*}
It satisfies the Jacobi identity and is nilpotent, and $(\ad e_1)^6e_2=te_7$. So its class is seven for $t\ne0$. For $t=0$ it becomes the given law if one puts
\[ e_1=X_1,\quad e_2=X_8+2X_1,\quad e_i=X_{10-i}\ (3\le i\le7),\quad e_8=X_4-X_2 . \]
Suppose that $\mathcal V$ is a component of $N_8$. The general law of the family has class six. The laws of class at most six form a closed set that is stable under $\GL_8(\C)$, so it contains $\mathcal V$. On the other hand a general law of the family lies in no other component, so it has a neighborhood in $N_8$ that is contained in $\mathcal V$. But each of its neighborhoods contains laws of class seven. This is a contradiction.
\end{proof}
The identities in this proof are checked by the program \texttt{family5.py}. The family is printed in \cite[p.~15]{AGVG} as $\mu^5_\lambda$, and Proposition 2 there states that the closure of its orbits is a component of dimension $57$. We have not examined whether the rest of the list is complete.

\section*{Availability and use of AI}
\emph{Availability.} The programs are in the folder \path{papers/codim-three/ancillary} of the author's own public repository
\begin{center}
\url{https://github.com/paglijoh-code/gap-algebras-three-forms}.
\end{center}
The command \texttt{sh run.sh} runs all of them in a few seconds. It needs Python 3 and the package SymPy. Apart from the quoted Theorem~\ref{thm:metabelian}, the proof of Theorem~\ref{thm:main} depends on one of them, \texttt{three\_generators.py}, and only for the families in Table~\ref{tab:families}. Proposition~\ref{prop:family} depends on \texttt{family5.py}. The program \texttt{two\_generators.py} repeats the calculation in Lemma~\ref{lem:invariant}.

\emph{Use of AI.} The results were discovered with AI research tools directed by the author. The text of this paper was written mainly by AI tools. AI systems also searched the literature and checked the proofs.
Three of these checks were made by AI systems that had not written the paper. The first one read an earlier version.
All of this was internal review by AI. It was not outside review.

\emph{Reading.} The author has read the abstract and the introduction, and relies on checks by AI systems for the rest. No person has checked the proofs line by line. There has been no peer review by a journal.

\emph{Formal proof.} The results of this paper have not been formalized.

\end{document}